\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.06in]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,microtype,enumitem,xcolor}
\definecolor{ink}{RGB}{27,65,101}
\definecolor{sea}{RGB}{0,99,91}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=ink,bookmarksnumbered,
  pdfauthor={Xuyang Peng},pdftitle={Undecidability of smoothability for topological four-manifolds}]{hyperref}
\usepackage{bookmark}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,itemsep=3pt,topsep=5pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F_2}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\cD}{\mathcal D}
\newcommand{\ks}{\operatorname{ks}}
\newcommand{\TOP}{\mathrm{TOP}}
\newcommand{\Int}{\operatorname{int}}
\newcommand{\cs}{\mathbin{\#}}
\newcommand{\sumof}[2]{\mathop{\#}\nolimits_{#1} #2}
\newcommand{\rel}[1]{\langle\!\langle #1\rangle\!\rangle}
\title{\vspace{-1.65em}Undecidability of smoothability for\\topological four-manifolds}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\vspace{-1.5em}
\begin{abstract}
No algorithm decides whether a closed connected oriented topological
four-manifold given by a Freedman--Zuddas certificate admits a smooth
structure. This answers Question~1.6 of Bastl et al. The problem remains
undecidable for a fixed odd indefinite integral intersection form, fixed
free abelian first homology and vanishing Kirby--Siebenmann invariant.

We fix a simply connected topological four-manifold \(N\) and vary only a
triangulated smooth summand \(A\) in \(N\cs A\). A single circle surgery
on a spin manifold produces \(A\). When the circle is nullhomotopic,
the surgery splits off an odd summand that makes \(N\) smoothable after
connected sum. When the circle maps to a central involution in a finite
quotient, one change of spin structure corrects all lifted framings in
a finite cover. Furuta's inequality then obstructs smoothability.
We construct a finite presentation in which these two cases are
recursively inseparable.
\end{abstract}

\section{The decision problem}

A triangulation of a topological four-manifold already gives a smoothing.
To ask whether a smoothing exists, one therefore needs an input format
that also describes nontriangulable manifolds. Freedman and Zuddas
\cite{FZ} gave such a finite description. They triangulate a compact part
of a punctured manifold and include data for cutting off and capping its
end. Bastl et al.\ \cite[Question~1.6]{Bastl} ask whether one can decide
the existence of a smooth structure, suggesting this description for
general fundamental groups.

\begin{theorem}\label{thm:main}
There is no algorithm that halts on every valid Freedman--Zuddas
certificate of a closed connected oriented topological four-manifold
\(M\) and decides whether \(M\) admits a smooth structure.
The problem remains undecidable under the simultaneous restrictions
\[
  \ks(M)=0,\qquad H_1(M;\Z)\cong\Z^b,\qquad
  Q_M\cong p\langle 1\rangle\oplus q\langle-1\rangle
\]
for fixed positive integers \(b,p,q\). Here \(Q_M\) is the integral
intersection form modulo torsion.
\end{theorem}

We use the three items on pp.~72--73 of \cite{FZ}, with any standard
effective encoding of their finite PL data. Validity is a promise.
The family witnessing the theorem is stably smoothable, even with a
uniform number of stabilizations by \(S^2\times S^2\), as follows from
the next result.

\begin{theorem}\label{thm:fixed}
There is a fixed closed simply connected oriented topological
four-manifold \(N\), with form \(2kE_8\) for some positive integer \(k\)
and \(E_8\) positive definite, with the following property. Given an oriented triangulation of a closed
connected smooth four-manifold \(A\), it is undecidable whether \(N\cs A\)
is smoothable. This holds on a computable family of doubles of
four-dimensional handlebodies with handles of index at most two.
On this family \(N\cs A\) satisfies the restrictions of
Theorem~\ref{thm:main}.
\end{theorem}

Indeed, \(\ks(N)=0\), so some fixed stabilization of \(N\) admits a
smoothing \cite[Theorems~9.9 and 12.2]{FNOP}. The simply connected
case of the decision problem remains separate. Bastl et al.\
\cite[Remark~1.7]{Bastl} explain its relation to the \(11/8\)-conjecture.
Our examples have infinite fundamental group.

\begin{cor}\label{cor:triangulate}
Under the promises of Theorem~\ref{thm:main}, existence of a
triangulation and existence of a PL structure are both undecidable.
\end{cor}
\begin{proof}
In dimension four a triangulation gives a PL structure and hence a
smoothing \cite[Lemma~8.1]{Bastl}. Smooth manifolds admit compatible
triangulations.
\end{proof}

\subsection{The two outcomes of one surgery}

Start with a closed smooth spin four-manifold \(X\). For an integrally
nullhomologous circle \(c\) in \(X\), perform surgery with the framing
over which the spin structure fails to extend. Denote the result by
\(A\). The failure is independent of the spin structure on \(X\).
Its behavior in covers depends on the element \(w\in\pi_1X\)
represented by \(c\).

If \(w=1\), the surgery takes place up to isotopy in a ball. It gives
a simply connected odd summand of rank two. Combining just this
summand with \(N\) brings the form into the odd indefinite range of
Freedman's classification.

Now suppose a finite quotient
sends \(w\) to a central element \(z\) of order two. Dividing out by
\(z\) defines a cover in which \(c\) lifts with degree one on each
sheet. Before surgery, the map to \(\langle z\rangle\) on the covering
subgroup changes the spin structure on \emph{every} lift. After
surgery we have a spin cover of \(A\). The cover of \(N\cs A\) contains
one copy of \(N\) per sheet, and we choose \(k\) so that their total
signature forces a violation of the \(10/8\)-inequality.

The following algebraic statement supplies the circles. Recall that
two sets \(I,J\subset\N\) are \emph{recursively inseparable} if no
recursive set contains \(I\) and misses \(J\).
\begin{lemma}\label{lem:words}
There are a fixed finite presentation
\(G=\langle g_1,\ldots,g_s\mid r_1,\ldots,r_t\rangle\) with free abelian
abelianization of positive rank, a total computable sequence of words
\(w_e\) in the commutator subgroup of the free group on the generators,
and disjoint recursively inseparable sets \(I,J\subset\N\) such that
\begin{enumerate}
\item if \(e\in I\), then \(w_e=1\) in \(G\),
\item if \(e\in J\), some epimorphism \(\rho:G\to F\) onto a finite
\(2\)-group sends \(w_e\) to a central involution.
\end{enumerate}
\end{lemma}

Triviality and the existence of such a finite image can each be
detected by a search that halts on positive instances. If we promised that one of the two cases holds, running both searches
in parallel would decide between them. Our construction gives valid
inputs for \emph{all} indices, including those where neither search
succeeds.

Section~\ref{sec:top} proves Theorem~\ref{thm:fixed} from
Lemma~\ref{lem:words}. Section~\ref{sec:cert} gives the uniform passage to
certificates. Its key point is that the preliminary surgeries used by
Freedman and Zuddas can turn every variable summand into the same
smooth manifold. Section~\ref{sec:group} proves the lemma.

\subsection{Related work}

Classical reductions from group presentations construct triangulated
manifolds and ask whether they are homeomorphic, or whether they are
homeomorphic to one fixed manifold. See Friedl, Hirsch and Kegel
\cite{FHK} for the homeomorphism problem and \cite{Peng} for
four-sphere recognition. Ren \cite[Section~9]{Ren} uses spin-compatible
five-dimensional two-handles in proving unrecognizability of
\(\sumof{2}{(S^2\times S^2)}\). In dimension four all the triangulated
inputs to these problems are smoothable.

The choice of summand can change smoothability. Fr{\o}yshov
\cite[Proposition~1.1 and subsequent discussion]{Froy} gives
nonsmoothable sums with a nonstandard negative definite summand,
and points out that in the simply connected case adding \(\CP^2\)
to that summand gives a smoothable manifold. Nakamura
\cite[Theorem~1.5 and Section~2]{Nak} uses local coefficients to
obstruct smoothing even after adding products to a simply connected
manifold with even definite form of rank \(16k\). Our variable summands
have a common ordinary intersection form. The word represented by
one surgery circle determines whether the local splitting argument
or a covering obstruction applies on the two inseparable sets.

Friedl, Hambleton, Melvin and Teichner
\cite[Theorems~1.2 and 1.6, Remark~1.7]{FHMT} obstruct smoothability
by finding a nonstandard definite intersection form in a finite cover.
Their Theorem~1.6 uses an element of order at least three in a finite
image and the vanishing of the second homology of the kernel to obtain
definiteness. Bohr \cite[Theorem~3]{Bohr} uses Furuta's theorem in spin
covers to bound the signature for even forms and under hypotheses on
finite abelian covers. We arrange a spin cover by the framing choice
and a character of a finite-index subgroup. The covering group may be
nonabelian. A bound linear in the degree on the extra second homology
suffices for our argument.

On the group side, the profinite word problem asks whether a word
dies in every finite quotient. Its undecidability for a fixed
presentation follows from work of Slobodskoi, as explained by Bridson
and Wilton \cite[Theorem~2.1]{BW}. In our first case the circle must
actually be nullhomotopic. We adapt the counter-machine simulation of
Kharlampovich, Myasnikov and Sapir \cite[arXiv version, Sections~2--4 and 6]{KMS}.
We impose relations that kill accepting computations in the presented
group. For a rejecting computation we use one finite component of
the configuration graph to detect the word in a finite-dimensional
representation. Marking all counters makes the surviving element central.

\section{Changing the spin framing}\label{sec:top}

Throughout, manifolds and connected sums are oriented. We use \(b_i\)
for rational Betti numbers. Surgery on a framed embedded circle
replaces \(S^1\times\Int D^3\) by \(D^2\times S^2\). The framing specifies
the boundary identification. General position for loops and their
homotopies shows that removing the open tube induces an isomorphism
on fundamental groups. Van Kampen's theorem thus gives the quotient
by the normal closure of the circle. Surgery increases the Euler
characteristic by two and preserves the signature, the latter by the
oriented surgery trace.

\subsection{A family of triangulated doubles}

There are two oriented normal framing classes on a circle in a
four-manifold, since \(\pi_1\mathrm{SO}(3)=\Z/2\). On a spin manifold
exactly one of them allows a given spin structure to extend across
the surgery trace. Indeed, the normal framing induces a spin structure
on the tangent line of the circle, and this structure must bound over
the core disk. The generator of \(\pi_1\mathrm{SO}(3)\) changes the lift
of the frame around the circle by the nontrivial deck transformation
of the spin double cover. Thus it interchanges the two spin structures.
Equivalently, the spin structure on the boundary \(S^1\times S^2\)
must agree with the restriction from \(D^2\times S^2\), which has a
unique spin structure. Changing the original spin structure by a
class \(\alpha\in H^1(-;\F)\) switches the extending framing precisely
when \(\alpha\) evaluates to one on the circle.

\begin{lemma}\label{lem:spin}
Let \(X\) be a closed connected smooth spin four-manifold and let
\(c\subset X\) be an embedded circle trivial in \(H_1(X;\F)\).
For one framing class surgery gives a spin manifold, and for the
other it gives a nonspin manifold.
\end{lemma}
\begin{proof}
Fix a spin structure. Every spin structure on the exterior of \(c\)
is the restriction of one on \(X\), since restriction is an isomorphism
on \(H^1(-;\F)\) and the sets of spin structures are torsors for these
groups. All these structures give the same extending framing by the
evaluation rule. For the other framing none matches the spin structure
on the inserted piece.
\end{proof}

Use the presentation in Lemma~\ref{lem:words}. In
\(Y=\sumof{s}{(S^1\times S^3)}\) choose disjoint embedded circles representing the \(t\) relators,
and fix a spin structure on \(Y\). Surgery on all these circles with
extending framings gives a smooth spin manifold \(X\) with
\(\pi_1X=G\). For each \(e\), put a further circle representing \(w_e\)
in the complement of the relator link in \(Y\). Denote its image
in \(X\) by \(c_e\). The word has zero exponent sum in each generator,
so the circle is integrally nullhomologous even in \(Y\). Define
\(A_e\) by surgery on \(c_e\) with the nonextending framing.

\begin{prop}\label{prop:construct}
One can fix the above choices so that a triangulation of \(A_e\)
as a double is computable from \(e\). Each \(A_e\) has odd indefinite
intersection form and
\begin{align}
 \pi_1 A_e&=G/\rel{w_e},&
 H_1(A_e;\Z)&\cong G_{\mathrm{ab}}\cong\Z^b,\label{eq:hom}\\
 \chi(A_e)&=2-2s+2(t+1),&
 \sigma(A_e)&=0.\label{eq:chi}
\end{align}
\end{prop}

\begin{proof}
Let \(B\) be the four-dimensional handlebody with one \(0\)-handle and
\(s\) one-handles. Realize \(Y=\partial(B\times[0,1])\), with corners
rounded. The inclusion of \(\partial B\times\{1/2\}\) induces the usual
identification of free groups. For instance, each of \(\partial B\)
and \(B\) has the same free basis of loops through the one-handles,
and van Kampen applies to the double.

Draw the link in this three-dimensional slice. For every occurrence
of a letter take a separate strand through the corresponding handle
in the appropriate direction. Connect consecutive ends by disjoint
polygonal arcs in the punctured three-sphere at the \(0\)-handle.
Finitely many such arcs can be put in general position, also relative
to the previously fixed relator link. For the empty word use a small
circle in a ball. One may enumerate
rational polygonal choices in PL charts and test disjointness. Only
the free homotopy classes matter.

Choose framed solid torus neighborhoods in the slice. The framing
together with the interval direction gives a framing in \(Y\). One
full twist switches its class, by the map
\(\pi_1\mathrm{SO}(2)\to\pi_1\mathrm{SO}(3)\). Attach four-dimensional
two-handles to \(B\) along the framed link and call the result \(W\).
Then \(\partial(W\times[0,1])\) is both the double of \(W\) and the
result of the indicated circle surgeries on \(Y\). In fact each
product two-handle attaches along
\(S^1\times D^2\times[0,1]\) and contributes \(D^2\times S^2\)
to the new boundary. All these operations are effective with finite
PL handles. A polygonal knot has a solid torus neighborhood obtained
by joining normal disks along its successive segments. Closing a
product parametrization and then applying one meridional twist gives
two successive framings. Triangulate the handles and subdivide the
attaching regions to make the gluings simplicial, then double.
Compare \cite[Lemma~8.2]{Bastl}.

To choose the relator framings, try both possibilities at each
component and select a spin \(X\). A closed oriented smooth
four-manifold is spin exactly when every \(u\in H^2(-;\F)\) has
\(u^2=0\), by the Wu formula and mod-two Poincar\'e duality. This
test is finite using simplicial cochains and cup products. The
extending framings give at least one success. Conversely a spin
structure on any successful output restricts to the common exterior
and extends back over the original tubes, since
\(H^1(S^1\times D^3;\F)\to H^1(S^1\times S^2;\F)\) is an isomorphism.
Thus we can fix \(X\) and an inducing spin structure on \(Y\) once
and for all. For the last circle, test two successive framings and
choose the nonspin output, unique by Lemma~\ref{lem:spin}.

The surgery formulas give \eqref{eq:hom} and \eqref{eq:chi}.
By duality and universal coefficients, \(H_2(A_e;\Z)\) is free, and
\(H^3(A_e;\Z)\cong H_1(A_e;\Z)\) has no two-torsion. Hence every
mod-two class in degree two lifts integrally. The nonzero square
detected by the spin test gives an odd integral square. The signature
is zero, so the form is indefinite.
\end{proof}

\subsection{A nullhomotopic circle}

We recall a useful general position fact, including its relative form.
A homotopy of a finite disjoint union of circles in a smooth
four-manifold between two embeddings can be perturbed relative to
the ends to an isotopy. For the derivative in the circle direction,
the zero condition has codimension four on a two-dimensional parameter
space. For two distinct source points at the same time the diagonal
condition has codimension four on a three-dimensional parameter space.
Transversality first gives immersions and then excludes double points
off the diagonal. One can work in any open set containing the homotopy
and use isotopy extension there. In particular a nullhomotopic link
can be moved to standard circles in disjoint balls.

Write \(E_0,E_1\) for the results of surgery on a small standard
circle in \(S^4\) with the extending and nonextending framings,
respectively. Both are simply connected, with second Betti number two and signature
zero. By Lemma~\ref{lem:spin}, \(E_0\) is spin and \(E_1\) is nonspin.
For \(e\in I\) the circle \(c_e\) is nullhomotopic in \(X\).
Transporting its framing into a ball gives
\begin{equation}\label{eq:split}
                 A_e\cong_{\mathrm{diff}} X\cs E_1 .
\end{equation}
Indeed the local surgery contributes one of the two summands, and
\(X\cs E_0\) would be spin.

Set \(k=t+2\), and take \(N\) as in Theorem~\ref{thm:fixed}.
We use Freedman's classification \cite{Freedman} in the form
\cite[Theorem~12.2]{FNOP}. The form \(2kE_8\) is even unimodular
with signature \(16k\), so \(N\) exists with \(\ks(N)=0\).
Let
\[
                           M_e=N\cs A_e.
\]
Additivity gives \(\ks(M_e)=0\) \cite[Theorem~9.2]{FNOP}.
By Proposition~\ref{prop:construct} the forms of the \(M_e\) are odd
indefinite unimodular with the same rank and signature. Such forms are
diagonal over \(\Z\) and are determined by these two numbers
\cite[discussion after Remark~8.12]{FNOP}. In particular, writing
\(q=t+1-s+b\), we have \(b_2(A_e)=2q\), \(q>0\), and \(p=16k+q\)
in Theorem~\ref{thm:main}.

The simply connected manifold \(N\cs E_1\) also has vanishing
Kirby--Siebenmann invariant, and has odd indefinite form of rank
\(16k+2\) and signature \(16k\). The same classification gives
\[
   N\cs E_1\cong_{\TOP}
    \bigl(\sumof{16k+1}{\CP^2}\bigr)\cs\overline{\CP^2} .
\]
Consequently \eqref{eq:split} gives a smoothing of \(M_e\) for every
\(e\in I\). Only the simply connected part is classified here.

\subsection{A spin cover from a central involution}

Fix \(e\in J\). Choose \(\rho:G\to F\) as in
Lemma~\ref{lem:words}, and put
\[
 z=\rho(w_e),\qquad K=\rho^{-1}(\langle z\rangle),\qquad
 d=[G:K].
\]
The regular cover \(\widehat X\to X\) with subgroup \(K\) has
\(d\) lifts of \(c_e\), each of degree one, since \(w_e\) maps to the
identity in \(F/\langle z\rangle\). The character
\begin{equation}\label{eq:twist}
  \alpha\colon\pi_1\widehat X=K
           \xrightarrow{\ \rho|_K\ }\langle z\rangle
           \xrightarrow{\ \cong\ } \F
\end{equation}
evaluates to one on all of them. Indeed, after choosing paths to
the lifts, their projections represent conjugates of \(w_e\) or its
inverse, all of which map to \(z\).

Pull back the spin structure on \(X\). It fails to extend at each
lifted framing because the tubes lift with degree one. Twisting it
by \(\alpha\) changes the extension condition at every lift. Performing
all \(d\) surgeries now gives a smooth spin manifold \(\widehat A\).
It is a connected \(d\)-sheeted cover of \(A_e\), since the connected
exterior is filled by \(d\) identical copies of the new piece. The
character in \eqref{eq:twist} is used on \(\widehat X\), before the
surgeries kill the lifted circles.

To bound the second Betti number, use the epimorphism
\[
 \pi_1Y\longrightarrow G\longrightarrow F/\langle z\rangle .
\]
It kills every relator and the last word. Thus we may also construct
\(\widehat A\) by doing \(d(t+1)\) surgeries on the corresponding
connected cover \(\widehat Y\) of \(Y\). The free subgroup formula
gives \(b_1(\widehat Y)=1+d(s-1)\), while
\(\chi(\widehat Y)=d(2-2s)\). Hence \(b_2(\widehat Y)=0\). Each surgery
raises \(\chi\) by two and cannot increase \(b_1\), so
\begin{equation}\label{eq:bound}
       b_2(\widehat A)\le 2d(t+1),\qquad \sigma(\widehat A)=0 .
\end{equation}

Each connected sum ball lifts to \(d\) disjoint balls. Filling these
with punctured copies of \(N\) gives the cover
\[
                  \widehat M=\widehat A\cs
                     \bigl(\sumof{d}{N}\bigr).
\]
Every smoothing of this topological manifold would be spin. On
\(\widehat A\) all degree-two mod-two squares vanish since it is spin.
On \(N\) they vanish by integral lifting and evenness. The mod-two
pairing of the connected sum is the orthogonal sum of the pairings,
so the Wu formula gives the assertion for any smoothing, regardless
of the regularity of the splitting spheres.

A smoothing of \(M_e\) would pull back to \(\widehat M\). Take a
smooth connected sum of this cover with one \(S^2\times S^2\) to
ensure indefiniteness. Furuta's theorem \cite[Theorem~1 and the
start of Section~2]{Furuta} gives
\(b_2\ge \tfrac54|\sigma|+2\) for the resulting closed smooth spin
manifold, with arbitrary first Betti number. Since \(\sigma(\widehat M)=16kd\), \eqref{eq:bound} gives
\[
       20kd+2\ \le\ b_2(\widehat M)+2\
          \le\ 16kd+2d(t+1)+2 .
\]
This contradicts \(4k>2(t+1)\). Thus \(M_e\) is nonsmoothable for
every \(e\in J\).

\begin{proof}[Proof of Theorem~\ref{thm:fixed} assuming Lemma~\ref{lem:words}]
Run the proposed algorithm on the triangulation of \(A_e\) from
Proposition~\ref{prop:construct}. The set of indices for which it
answers yes is recursive, contains \(I\), and misses \(J\).
\end{proof}

The same construction also gives a decision problem entirely within
the smooth category.
\begin{cor}\label{cor:cover}
For triangulated closed connected oriented smooth four-manifolds,
the existence of a finite-sheeted spin cover is undecidable, even
if the cover is required to be regular of degree a power of two.
It is also undecidable whether the universal cover is spin.
\end{cor}
\begin{proof}
For \(e\in J\) the spin cover of \(A_e\) constructed above has deck
group \(F/\langle z\rangle\), a finite \(2\)-group. Its spin structure
pulls back to the universal cover. For \(e\in I\), every
cover of \(A_e\) contains a punctured copy of \(E_1\), by
\eqref{eq:split} and simple connectivity of \(E_1\). Removing a ball
preserves \(H^2(-;\F)\), so this piece is nonspin. Any of these algorithms
would separate \(I\) from \(J\) by its negative answers.
\end{proof}

For a finite fundamental group given by a multiplication table and an
isomorphism from \(\pi_1\), Bastl et al.\ \cite[proof of Lemma~8.22]{Bastl}
compute \(w_2\) of the universal cover. That cover is then itself finite,
so this also decides existence of a finite spin cover. One can test the
regular covers of \(2\)-power degree by enumerating the normal subgroups
of \(2\)-power index and applying the same spin test. Our family has
\(b_1>0\).

\section{One set of end data for all inputs}\label{sec:cert}

A finite description theorem by itself supplies no uniform procedure
for converting the triangulations of \(A_e\) into certificates for
\(N\cs A_e\). We give the conversion here. We first isolate a
property of the doubles that lets us keep even the ambient auxiliary
cobordism fixed.

\begin{lemma}\label{lem:standard}
There is a fixed simply connected smooth manifold
\[
                   P=\bigl(\sumof{t}{E_0}\bigr)\cs E_1
\]
such that \(s\) circle surgeries in \(A_e\) killing the original
generators give \(P\) for every \(e\). The identification can be
taken relative to a small ball reserved for connected sum.
\end{lemma}

\begin{proof}
In \(Y\) reserve the standard core circles, one in each
\(S^1\times S^3\), and a ball away from them. Arrange the relator
circles and the last circle disjointly from these by general position.
Use framings on the cores extending the same spin structure on \(Y\)
as the relator framings. Since the neighborhoods are disjoint, we
can do the core surgeries first.

Surgery on a core in \(S^1\times S^3\) gives \(S^4\) for either
framing. For the product framing this is the decomposition of
\(\partial(D^2\times D^3)\) into \(S^1\times D^3\) and \(D^2\times S^2\).
The other gluing differs by a loop of rotations of \(S^2\) that extends
over the exterior \(S^1\times D^3\). One can take this loop constant
on a small arc and place the connected sum balls there. Thus the
core surgeries leave \(S^4\) with its unique spin structure.

On the common exterior the spin structure has been preserved.
The \(t\) relator framings still extend and the last framing still
fails to extend. In the complement of the reserved ball in \(S^4\)
the remaining link is isotopic to standard circles in disjoint balls
by general position as above. Transporting the framings gives exactly
the claimed connected sum. All identifications can use the same
reserved ball in the standard model.
\end{proof}

\subsection{The fixed construction}

We recall the orientable case of Freedman--Zuddas
\cite[pp.~67--73, in particular (11)]{FZ}. When the Kirby--Siebenmann
invariant vanishes, they delete the interior of a ball and then
puncture at a second interior point. Choose a smoothing of the
resulting noncompact manifold. Double along the boundary, and perform
finitely many preliminary circle surgeries to make the double simply
connected. Denote the resulting two-ended manifold by \(D'\).
A smooth proper \(h\)-cobordism connects \(D'\) to a standard model
with two points removed. A sphere far out on the model end and a
finite part of the cobordism allow one to obtain a locally flat
cutting sphere on the original end.

The three certificate entries are the initial deletion choice, a
triangulated compact part of the punctured manifold, and the finite
portion of the cobordism specified in item~3 of \cite[p.~73]{FZ}.
This portion includes the data near the sphere and the relevant
middle-level handle spheres and towers, together with their
generalized flow lines. The compact part contains the bottom end
data and has room for cells presenting the fundamental group and
carrying a basis of integral second homology. Recovery keeps the
compact side of the cut, restores the initial deletion and caps
the cut with a ball.

Make the two deletions in \(N\), and write \(U\) for the resulting
simply connected manifold with one end and boundary \(S^3\). Choose
a smoothing of \(U\) \cite[Theorem~9.1]{FNOP} and mark a small closed
smooth ball \(B_*\) in its interior. For a closed smooth summand \(L\)
write \(U(L)\) for the result of replacing \(B_*\) by \(L\) minus an
open ball, with the usual oriented gluing. Use the fixed manifold
\(U(P)\) in the construction of \cite{FZ} for \(N\cs P\). Its double
is already simply connected, so we take
\[
                         D'=\operatorname{double}(U(P)).
\]
We explain how to keep the whole region to be replaced away from
the end data. The punctured \(P\) has a finite two-dimensional spine.
Indeed, the exterior of the standard circle in \(S^4\) is
\(D^2\times S^2\). The surgery glues a second such piece by a loop
of rotations of \(S^2\), so each \(E_j\) is an \(S^2\)-bundle over
\(S^2\). The part over one hemisphere has handles of indices zero
and two. The part over the other, relative to its boundary, has
handles of indices two and four by duality. Taking connected sums
and omitting the final four-handle gives a handlebody with one
zero-handle and only two-handles attached. A spine is obtained by
joining the core disks to the cone on their attaching link in the
zero-handle, as in the higher-dimensional construction in
\cite[proof of Lemma~2.6]{FHK}. Arbitrarily small regular neighborhoods of the spine
give the same punctured manifold with an outer boundary collar
removed.

In \cite[pp.~70, 72]{FZ} the sphere on the model end is chosen so
that the region reached at the bottom by the end construction avoids
a fixed compact two-complex \(T\) carrying \(H_2(D';\Z)\). Include
in \(T\) the spines of the two punctured copies of \(P\), together
with finite two-dimensional supports of cycles carrying the second
homology from the two copies of \(U\). These suffice by
Mayer--Vietoris along the gluing spheres. Take the finite end portion
with bottom data disjoint from \(T\), shrinking the PL neighborhoods
in item~3 if necessary. By compactness we can take matching small
regular neighborhoods of the two spines disjoint from those data.
We use these neighborhoods as the inserted pieces from now on,
absorbing the outer collars into the fixed part. In particular the
gluing spheres and their small collars are disjoint from the end
construction.

Fix a large triangulated compact part of \(U(P)\) as in item~2,
with the inserted piece a subcomplex after subdivision. Its complement
in this compact part, retaining the common boundary, will be denoted
by \(C\). We take the compact part large enough to carry the second
homology of \(N\) and the end data. The fixed finite inputs needed
below are \(C\) with its marked gluing sphere, the ball-deletion
choice and the end data with their attachments to \(C\).

\subsection{Substitution in the compact part}

On input \(e\), replace the punctured \(P\) by the punctured
triangulated \(A_e\), leaving \(C\) and all the end data unchanged.
This is effective. For example, use a small simplex in a subdivision
for the ball on the variable side, and fix a PL identification of the
marked sphere with the boundary of a simplex up to subdivision.
The gluing reverses the boundary orientation. We may use any small
coordinate ball on the variable side, as such balls are related by
ambient isotopy. Subdivisions at the gluing can be confined to a
collar.

We verify the certificate promises. The new compact part belongs to
\(U(A_e)\). The two-skeleton of the punctured summand carries generators
and relations for its fundamental group and cycles for its integral
second homology. The separating \(S^3\) contributes neither first nor
second homology. Thus together with the fixed part we have the required
cells, by van Kampen and Mayer--Vietoris.

In the double of \(U(A_e)\), perform the surgeries of
Lemma~\ref{lem:standard} in both halves, in mirror pairs.
They kill the fundamental group of each half, and the doubling
boundary is connected and simply connected. By the relative
identification in the lemma, the surgered double is precisely the
fixed \(D'\) up to a diffeomorphism equal to the identity on the
unchanged regions. In particular the fixed proper \(h\)-cobordism
serves for this input, with identical end data and identical bottom
attachments. The preliminary surgeries and the identifying
diffeomorphism witness validity and need not be computed.

Finally the cutting sphere is in the unchanged region. Both cappings
in \cite[(11)]{FZ} are disjoint from the substitution, so recovery
gives \(N\cs A_e\). The fixed finite data can be built into one
algorithm. No uniform choice of certificates from intersection forms
is needed.

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Lemma~\ref{lem:words}]
The construction produces a valid certificate for every \(e\).
Applying a decision algorithm to it would again give a recursive
separator of \(I\) and \(J\).
\end{proof}

\section{A word that vanishes or survives centrally}\label{sec:group}

We prove Lemma~\ref{lem:words}. We follow the use of fully marked
central elements in \cite[arXiv version, relation G5(c) and proof of
Lemma~4.8]{KMS}. A mark after the last increment lets a relation
test for zero. Once every counter is marked, the configuration vector
in our finite representation is fixed by all ordinary shifts. For
the finite images we adapt the truncation argument of
\cite[arXiv version, proofs of Theorems~4.17 and 6.1]{KMS}.
Theorem~4.17 assumes a global halting condition on a symmetrized
machine. The proof of Theorem~6.1 already uses finiteness for an
individual input to obtain a finite image, paired with vanishing
in periodic images on the other side. We need vanishing in \(G\)
itself on one side and a central involution in a finite image on
the other.

\subsection{A clock and finite components}

Let \((\varphi_e)_{e\in\N}\) be a standard enumeration of the partial
computable functions, with \(\N=\{0,1,\ldots\}\). Set
\[
 I=\{e:\varphi_e(e)=0\},\qquad J=\{e:\varphi_e(e)=1\}.
\]
If a recursive set contained \(I\) and missed \(J\), let \(a\) index
its characteristic function. Output zero at \(a\) would put \(a\)
in \(I\), and output one would put \(a\) in \(J\). Both are
contradictions.

Take a fixed deterministic counter machine with computable initial
configurations indexed by \(e\), accepting on \(I\) and rejecting on
\(J\). It uses increments, unconditional state changes, and pairs of
complementary branches testing one counter. The positive branch
decrements it and the zero branch leaves it unchanged. Both terminal
states are sinks. To see that these instructions suffice, simulate a
universal Turing machine with the scanned symbol in finite control
and two stacks for the rest of the tape. Encode a stack in a fixed
base with nonzero digits, top digit least significant and empty stack
zero. A push multiplies by the base and adds a digit. A pop divides
with remainder, returning a blank on the empty stack. Draining into
a scratch counter, either adding a fixed number per unit or recording
the remainder in finite control, and transferring back implements
these operations. Outputs other than zero and one can loop.

Add a counter \(h\), initially zero. Split every transition into its
original operation leading to a fresh intermediate state followed
by a forced increment of \(h\) leading to the old target. On the
entire configuration graph each edge now increases
\[
             2h+\boldsymbol{1}_{\{\text{intermediate state}\}}
\]
by one. Write \(q_+\) for the accepting state and \(m\) for the number
of counters including the clock. A configuration is a pair \((q,n)\)
of a state and \(n\in\N^m\).

\begin{lemma}\label{lem:component}
For \(e\in J\), the component of its initial configuration in the
undirected configuration graph is finite and contains no accepting
configuration.
\end{lemma}
\begin{proof}
Fix the terminal configuration reached on this input, including its
counter vector. The set of configurations flowing to it is closed
under traversing edges in either direction, by determinism and the
sink condition. Every backward path from it has bounded length by
the displayed height, and the graph has finite in-degree. Thus the
set is finite. It contains no other sink.
\end{proof}

\subsection{The presentation}

Use \(u^v=v^{-1}uv\) and \([u,v]=u^{-1}u^v\). Put
\(L=\{1,\ldots,m\}\). For each state \(q\) and subset \(S\subseteq L\)
take a generator \(u_{q,S}\). The other generators are
\[
                a_i,\ b_i,\ P_i\quad(i\in L),\qquad C.
\]
The letter \(a_i\) gives a shift and \(P_i\) gives a mark. The
auxiliary shift \(b_i\) will let us prove commutativity with finitely
many relations. Put
\[
            x_q=[u_{q,\varnothing},C],\qquad
            H=\langle a_i,P_i:i\in L\rangle.
\]
In particular \(x_q\) denotes a word. Impose the following relations.
\begin{enumerate}
\item For \(i\ne j\) the sets \(\{a_i,P_i\}\) and \(\{a_j,P_j\}\)
commute elementwise. Each \(b_j\) and \(C\) commute with \(H\).
\item For \(u=u_{q,S}\) impose
\[
 \begin{array}{lll}
    u^{a_i}=u^{b_i}, & u^{P_i}=u\,u_{q,S\cup\{i\}} & (i\notin S),\\[2pt]
    u^{a_i}=u,       & u^{P_i}=u                  & (i\in S).
 \end{array}
\]
\item Each \(x_q\) commutes with \(C\), every \(b_j\) and every
\(u_{p,S}\).
\end{enumerate}

\begin{lemma}\label{lem:ab}
The subgroup \(B_0=\langle x_q^g:q\text{ a state},\ g\in H\rangle\)
is abelian.
\end{lemma}
\begin{proof}
Let \(U_*\) be generated by the conjugates of all \(u_{p,S}\) by
words in the \(b_j\). It is normalized by \(H\). Indeed, the second
family of relations gives invariance under positive generators,
since \(H\) commutes with the auxiliary shifts. For \(i\notin S\)
we also have
\[
        u^{a_i^{-1}}=u^{b_i^{-1}},\qquad
        u^{P_i^{-1}}=u\,u_{q,S\cup\{i\}}^{-1}
        \quad (u=u_{q,S}).
\]
The first identity uses \([a_i,b_i]=1\), and the second uses that
\(P_i\) fixes the marked generator. The third family says that
\(x_q\) centralizes \(U_*\) and \(C\). It thus commutes with
\(x_p^g=[u_{p,\varnothing}^g,C]\) for every \(g\in H\). Conjugating
gives the assertion for any two generators of \(B_0\).
\end{proof}

Use additive notation on \(B_0\), with endomorphisms acting on the
right by
\[
          yT_i=y^{a_i}-y,\qquad yR_i=y^{P_i}-y .
\]
Operators for distinct counters commute. On the same counter the
order will matter. Complete the presentation by imposing \(x_{q_+}=0\)
and the relation below for each transition from \(q\) to \(p\).
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Operation & Relation\\
\midrule
Increment \(i\) & \(x_q=x_pT_i\)\\
Positive decrement of \(i\) & \(x_qT_i=x_p\)\\
Zero branch at \(i\) & \(x_qR_i=x_pR_i\)\\
Unconditional state change & \(x_q=x_p\)\\
\bottomrule
\end{tabular}
\end{center}
These are ordinary group relations, since \(yT_i\) abbreviates
\([y,a_i]\) and \(yR_i\) abbreviates \([y,P_i]\). This defines the
fixed finite presentation of \(G\). In its abelianization the marking
relations kill each \(u_{q,S}\) for nonempty \(S\), and all remaining
relations become identities on the surviving generators. In particular
\(G_{\rm ab}\) is free abelian of positive rank.

Associate to a configuration the word
\begin{equation}\label{eq:configuration}
         W(q,n)=x_qT_1^{n_1}\cdots T_m^{n_m}R_1\cdots R_m .
\end{equation}
For any legal transition the two words are equal in \(G\). For an
increment append the powers for the source vector and all marks to
the relation. For a positive decrement append the powers for the
target vector and all marks. For a zero branch the tested counter
has exponent zero, so its mark may be moved to the front, across
operators on other counters. State changes preserve the word directly.
Expanding \eqref{eq:configuration} at the initial configuration gives
a computable word \(w_e\) in the free commutator subgroup. Every
accepting computation gives \(w_e=1\) in the abstract group.

\subsection{A finite quotient for one rejecting computation}

Fix \(e\in J\) and let \(\cD\) be the component in
Lemma~\ref{lem:component}. Choose an integer \(D\) strictly larger
than every counter value in \(\cD\). Over \(\F\) take the vector
space \(U_0\) with basis
\[
       v_{q,S,n},\qquad S\subseteq L,\qquad
       n\in\{0,\ldots,D\}^{m},
\]
where \(q\) ranges over all states. Define three kinds of right
operators on the basis, writing \(\epsilon_i\) for the \(i\)-th
unit vector. Each entry means zero if the condition on the right fails.
\[
 \begin{array}{lll}
  v_{q,S,n}T_i&=v_{q,S,n+\epsilon_i}& i\notin S,\ n_i<D,\\
  v_{q,S,n}R_i&=v_{q,S\cup\{i\},n}& i\notin S,\\
  v_{q,S,n}T'_i&=v_{q,S,n+\epsilon_i}& n_i<D.
 \end{array}
\]
They are nilpotent. Operators for different counters commute, and
\(T'_i\) commutes even with \(T_i,R_i\) because it ignores the mark.

Put \(v_q=v_{q,\varnothing,0}\). Let \(D_0\subset U_0\) be the
smallest subspace invariant under all \(T_i,R_i\) that contains
\(v_{q_+}\) and the differences of the two sides of each transition
relation, with \(x_q\) replaced by \(v_q\) throughout. Let
\[
                 \pi:U_0\longrightarrow V=U_0/D_0 .
\]
The ordinary operators \(T_i,R_i\) descend to \(V\). We will use
\(T'_i\) only on \(U_0\).

\begin{lemma}\label{lem:detect}
The functional \(\lambda:U_0\to\F\) given by
\[
    \lambda(v_{q,S,n})=
    \begin{cases}
       1 & S=L\ \text{and }(q,n)\in\cD,\\
       0 & \text{otherwise}
    \end{cases}
\]
vanishes on \(D_0\).
\end{lemma}
\begin{proof}
It suffices to append any string of ordinary operators to a generating
vector of \(D_0\). Starting from \(v_{q_+}\) the state remains
accepting, so the value is zero. For a transition difference, first
ignore the cutoff \(D\). Both sides start with the same marked set.
Group the appended operators by counter, keeping their order on
each counter. To produce a nonzero fully marked term, an unmarked
counter requires a string \(T_i^{a}R_i\) with \(a\ge0\), and a
previously marked counter requires the empty string. If a condition
fails both terms give value zero.

Otherwise the resulting vectors are indexed by the two ends of
a legal edge. For an increment the target has one extra unit in
the specified coordinate, and for a decrement the source has one
extra unit. For a zero test the tested counter was already marked
at zero, so it is still zero on both sides. The two configurations
therefore lie in \(\cD\) together or both lie outside it. Restoring
the cutoff can only delete a term whose final vector has a coordinate
larger than \(D\), since the operators never decrease a coordinate.
Such a term was already outside \(\cD\). This proves the claim.
\end{proof}

It remains to realize this quotient space inside a finite group
satisfying all the presentation relations. Use the normal additive
group \(U_0\oplus V\) with right conjugation actions
\begin{equation}\label{eq:actions}
\begin{array}{rcl}
  (u,v)^{a_i}&=&(u(1+T_i),\,v(1+T_i)),\\
  (u,v)^{P_i}&=&(u(1+R_i),\,v(1+R_i)),\\
  (u,v)^{b_i}&=&(u(1+T'_i),\,v),\\
  (u,v)^C&=&(u,\,v+\pi(u)).
\end{array}
\end{equation}
All maps are invertible by nilpotence or the shear formula. Take the
semidirect product with the finite group of linear maps they generate.
Explicitly, with maps multiplied in right-action order, pairs multiply
by \((h,y)(h',y')=(hh',y^{h'}+y')\).

This semidirect product is a \(2\)-group. Let \(U_0^{(j)}\) be spanned
by the basis vectors of weight \(|S|+\sum_i n_i\ge j\), and put
\(V^{(j)}=\pi(U_0^{(j)})\). Each increment and mark takes the
\(j\)-th subspace into the \((j+1)\)-st wherever it is defined.
Filter \(U_0\oplus V\) first by \(U_0^{(j)}\oplus V\) down to
\(0\oplus V\), then by \(0\oplus V^{(j)}\) down to zero.
All the maps in \eqref{eq:actions}, including the shear, act trivially
on the successive quotients. In an adapted basis they belong to a
common unitriangular group over \(\F\), of order a power of two.
The normal additive group also has order a power of two.

Send \(u_{q,S}\) to \((v_{q,S,0},0)\) in the normal subgroup.
The first family of relations holds by the operator commutations and
equivariance of \(\pi\) for \(T_i,R_i\). The second holds since the
ordinary and auxiliary increments agree on an unmarked axis, and
marking an unmarked axis gives the required extra basis vector.
The commutator \(x_q\) maps to \((0,\pi(v_q))\), which commutes with
\(C\), the auxiliary shifts and the whole normal subgroup. This checks
the third family. On the second summand, taking commutators with
\(a_i,P_i\) applies \(T_i,R_i\), respectively. Thus \(D_0\) imposes
the accepting and transition relations.

If the initial configuration is \((q,n)\), the image of \(w_e\)
is \((0,\pi(v_{q,L,n}))\). It is nonzero by
Lemma~\ref{lem:detect}. All \(T_i,R_i\) kill the fully marked
vector, and the auxiliary shifts and \(C\) fix the second summand
pointwise. Consequently this element is central and has order two.
Taking \(F\) to be the image of \(G\) proves Lemma~\ref{lem:words}
and completes both reductions. \hfill\(\square\)


\clearpage
\begin{thebibliography}{99}
\bibitem{Bastl}
S.~Bastl et al.,
\href{https://doi.org/10.2140/agt.2026.26.3017}{Algorithms in 4-manifold topology},
\emph{Algebr. Geom. Topol.} \textbf{26} (2026), 3017--3049.

\bibitem{Bohr}
C.~Bohr,
\href{https://doi.org/10.1017/S0305004101005734}{On the signatures of even 4-manifolds},
\emph{Math. Proc. Cambridge Philos. Soc.} \textbf{132} (2002), 453--469.
\href{https://arxiv.org/abs/math/0002151v2}{arXiv:math/0002151v2}.

\bibitem{BW}
M.~R.~Bridson and H.~Wilton,
\href{https://doi.org/10.1007/s00222-015-0578-8}{The triviality problem for profinite completions},
\emph{Invent. Math.} \textbf{202} (2015), 839--874.
\href{https://arxiv.org/abs/1401.2273v3}{arXiv:1401.2273v3}.

\bibitem{Freedman}
M.~H.~Freedman,
\href{https://doi.org/10.4310/jdg/1214437136}{The topology of four-dimensional manifolds},
\emph{J. Differential Geom.} \textbf{17} (1982), 357--453.

\bibitem{FZ}
M.~Freedman and D.~Zuddas,
\href{https://doi.org/10.4310/MRL.2019.v26.n1.a5}{Certifying a compact topological 4-manifold},
\emph{Math. Res. Lett.} \textbf{26} (2019), 67--74.
\href{https://arxiv.org/abs/1810.05988}{arXiv:1810.05988}.

\bibitem{FHMT}
S.~Friedl, I.~Hambleton, P.~Melvin and P.~Teichner,
\href{https://doi.org/10.1093/imrn/rnm031}{Non-smoothable four-manifolds with infinite cyclic fundamental group},
\emph{Int. Math. Res. Not. IMRN} (2007), Art.~ID rnm031, 20~pp.

\bibitem{FHK}
S.~Friedl, T.~Hirsch and M.~Kegel,
The unsolvability of the homeomorphism problem,
\href{https://arxiv.org/abs/2603.23630v2}{arXiv:2603.23630v2}.

\bibitem{FNOP}
S.~Friedl, M.~Nagel, P.~Orson and M.~Powell,
A survey of the foundations of four-manifold theory in the topological
category, \href{https://arxiv.org/abs/1910.07372v3}{arXiv:1910.07372v3}.

\bibitem{Froy}
K.~A.~Fr{\o}yshov,
4-manifolds and intersection forms with local coefficients,
\href{https://arxiv.org/abs/1004.0077v2}{arXiv:1004.0077v2}.

\bibitem{Furuta}
M.~Furuta,
\href{https://doi.org/10.4310/MRL.2001.v8.n3.a5}{Monopole equation and the \(11/8\)-conjecture},
\emph{Math. Res. Lett.} \textbf{8} (2001), 279--291.

\bibitem{KMS}
O.~Kharlampovich, A.~Myasnikov and M.~Sapir,
\href{https://doi.org/10.1007/s13373-017-0103-z}{Algorithmically complex residually finite groups},
\emph{Bull. Math. Sci.} \textbf{7} (2017), 309--352.
\href{https://arxiv.org/abs/1204.6506v5}{arXiv:1204.6506v5}.

\bibitem{Nak}
N.~Nakamura,
\(\mathrm{Pin}^-(2)\)-monopole equations and intersection forms with
local coefficients of 4-manifolds,
\href{https://arxiv.org/abs/1009.3624v4}{arXiv:1009.3624v4}.

\bibitem{Peng}
X.~Peng,
Topological unrecognizability of the four-sphere,
\href{https://hexagonmath.org/abs/2612.02090v1}{Hexagon 2612.02090v1} (2026).

\bibitem{Ren}
Q.~Ren,
Three-relator universal group, four-relator Adian--Rabin family,
and unrecognizability of \(\#^2(S^2\times S^2)\),
\href{https://hexagonmath.org/abs/2611.00112v1}{Hexagon 2611.00112v1} (2026).
\end{thebibliography}
\end{document}